\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=16.1cm,textheight=25cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Nodal domains and uniform spectral gaps on nearly spherical ellipsoids},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title{Nodal domains and uniform spectral gaps on nearly spherical ellipsoids}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\begin{document}
\begin{abstract}
We determine the energy-ordered nodal domain counts in every fixed spherical-harmonic cluster of a sufficiently nearly spherical ellipsoid. The triaxial counts confirm the conjecture of Eswarathasan and Kolokolnikov, whereas the proposed oblate and prolate orders are reversed. We also obtain relative asymptotics for individual spectral gaps uniformly as two axes coalesce at arbitrary rates, with explicit leading coefficients at both axisymmetric limits.
\end{abstract}
\maketitle

\section{Introduction}
Let $\lambda$ be an eigenvalue of the positive Laplace--Beltrami operator on an ellipsoid in $\R^3$ with its induced metric. A nodal domain is a connected component of the nonzero set of a real eigenfunction. We divide all axes by their largest value when discussing a relative neighborhood of the sphere; the eigenvalues are scaled by the square of that value. For normalized axes sufficiently close to one, there is a cluster of $2\ell+1$ eigenvalues close to $\Lambda=\ell(\ell+1)$, the eigenvalue for spherical harmonics of degree $\ell$. We count eigenvalues with multiplicity in increasing order, and number the members of this cluster from zero to $2\ell$.

The spherical multiplicity makes this model a natural test of how a change of geometry selects eigenfunctions and hence their nodal topology. Classical separation of the Euclidean Laplace equation in confocal ellipsoidal coordinates goes back to Lam\'e in 1839; the associated polynomial solutions include the sphero-conal harmonics on the sphere (see \cite{VolkmerOld,Volkmer}). For the intrinsic Laplace--Beltrami operator on near-spherical ellipsoids, Eswarathasan and Kolokolnikov \cite{EK} derived first-order splitting matrices, obtained simplicity results in low-degree triaxial clusters, and formulated the ordered nodal count conjecture based on computations. Their preprint Conjecture 42 specifies three sequences, one for each type of nonspherical ellipsoid. The discussion preceding that conjecture already identifies the axisymmetric mode counts in terms of the azimuthal frequency. Volkmer \cite{Volkmer}, especially Sections 4--6 and 9, established the two-parameter regular Sturm--Liouville separation, spherical labels and analytic eigenbranches for triaxial ellipsoids. These results supply the starting point for our analysis. Maji, Mukherjee and Saha \cite{MMS} prove upper semicontinuity of nodal domain counts under general surface perturbations.

We determine exact counts in increasing energy order for each fixed degree throughout a punctured relative neighborhood of the spherical metric. A central analytic obstacle is that individual gaps near a repeated axis can collapse to order $h^p$, with $p$ as large as the harmonic degree. An absolute quadratic perturbation remainder can then exceed the leading splitting as the two axes coalesce. Uniform simplicity therefore calls for a relative gap estimate. The additional rotation symmetry at a repeated axis forces the same vanishing order in the full analytic compression, allowing direct control of those gaps and the continued separation labels.

For $\ell\ge1$ define $N_j$ and $\widehat N_j$ by
\begin{align}
 N_0&=\ell+1, & N_{2p-1}=N_{2p}&=2p(\ell+1-p)\quad(1\le p\le\ell),\\
 \widehat N_0&=\widehat N_{2\ell}=\ell+1,
 &\widehat N_{2p-1}&=2p(\ell+1-p)\quad(1\le p\le\ell),\\
 &&\widehat N_{2p}&=2p(\ell-p)+2\quad(1\le p<\ell).
\end{align}
The degree-zero cluster consists of constants and has one domain.
\begin{theorem}\label{main}
For each fixed degree $\ell\ge1$, there is a relative neighborhood of the sphere such that on every nonspherical ellipsoid in that neighborhood the ordered domain count of every nonzero real eigenfunction in the degree-$\ell$ cluster is as follows:
\[
\begin{array}{c|c}
 \text{axes}&\text{counts in increasing energy order}\\ \hline
 \text{oblate (two equal longer axes)}& (N_{2\ell},\ldots,N_0)\\
 \text{prolate (two equal shorter axes)}& (N_0,\ldots,N_{2\ell})\\
 \text{triaxial (three distinct axes)}& (\widehat N_0,\ldots,\widehat N_{2\ell}).
\end{array}
\]
Every distinct axis triple in this neighborhood has a simple degree-$\ell$ cluster.
\end{theorem}

The two axisymmetric orders in \cite[preprint Conjecture 42, (43)--(44)]{EK} are therefore reversed, whereas its triaxial formula holds. For $\ell\ge2$ the reversed sequences differ, since $2\ell\ne\ell+1$.

We next state a quantitative estimate for the spectral gaps of the ellipsoid. Write the triaxial axes as $a>b>c$, and set
\[
 \mu=1-c^2/a^2,\qquad h=\frac{a^2-b^2}{a^2-c^2},\qquad
 D_h=\operatorname{diag}(0,h,1).
\]
For $u\in S^2$, the angular momentum operators are
$J_i=-\ii(e_i\times u)\cdot\nabla$. On the complexified spherical-harmonic space of degree $\ell$ define $H_h=J_3^2+hJ_2^2$ and let its ordered eigenvalues be $H_0(h)<\cdots<H_{2\ell}(h)$ for $0<h<1$. Set $g_k(h)=H_k(h)-H_{k-1}(h)$ and
\[
 K_\ell=\frac{2\ell(\ell+1)}{(2\ell-1)(2\ell+3)},\qquad
 C_{\ell p}=\frac{2(\ell+p)!}{4^{2p-1}(\ell-p)!((p-1)!)^2}.
\]
\begin{theorem}\label{gaps}
For fixed $\ell\ge1$, the consecutive gaps in the true ellipsoidal cluster satisfy
\begin{equation}\label{truegap}
 a^2(\lambda_{j+1}-\lambda_j)=
 \mu K_\ell g_{2\ell-j}(h)(1+O_\ell(\mu)),\qquad 0\le j<2\ell,
\end{equation}
uniformly over $0<h<1$ for all sufficiently small $\mu>0$. Moreover
\begin{align}
 g_{2p}(h)&=C_{\ell p}h^p(1+O_\ell(h))\quad(h\downarrow0),\\
 g_{2\ell-2p+1}(h)&=g_{2p}(1-h),\\
 g_{2p}(h)&\asymp_\ell h^p,\quad
 g_{2\ell-2p+1}(h)\asymp_\ell(1-h)^p\qquad(1\le p\le\ell).
\end{align}
Consequently the smallest consecutive gap is comparable to
$\mu\min(h,1-h)^\ell/a^2$. In particular, all clusters below a fixed energy cutoff are jointly simple on sufficiently nearly spherical triaxial ellipsoids.
\end{theorem}
The negative coefficient of the angular momentum operator in the first-order spherical compression reverses the separation order. The spherical limit has a $(2\ell+1)$-dimensional eigenspace, and the nonspherical perturbation selects the separated modes. The triaxial nodal sequence is palindromic and survives that reversal, whereas the axisymmetric sequence is asymmetric for $\ell\ge2$. Section~\ref{sep} identifies the separation labels; the following sections establish the equivariant relative estimate, transfer it to the true Laplacian, and count the connected components of the nonzero set.

\section{Separation and spherical labels}\label{sep}
Rescale the ellipsoid by $1/a$ and pull it back to the sphere by $u\mapsto B^{1/2}u$, with $B=I-\mu D_h$. Its eigenvalues after rescaling are $a^2\lambda_j$. In this section denote a scaled eigenvalue by $\lambda$. Put $d=(0,h,1)$ and $P(t)=\prod_{i=1}^3(t-d_i)$. In any open octant, use the unique roots $r\in(0,h)$ and $s\in(h,1)$ of the numerator in
\begin{equation}\label{coord}
 \sum_{i=1}^3\frac{u_i^2}{t-d_i}=\frac{(t-r)(t-s)}{P(t)},\qquad
 u_i^2=\frac{(r-d_i)(s-d_i)}{P'(d_i)}.
\end{equation}
The rational function on the left is strictly decreasing between its poles, with opposite infinite limits at the two endpoints. Conversely the displayed residues are positive in the open rectangle and sum to one by comparison of leading terms. The inverse extends to a homeomorphism between the closed rectangle and the closed octant. In particular $r,s$ are globally continuous, as ordered roots of a real monic quadratic whose coefficients are polynomials in the $u_i^2$.

Logarithmically differentiating the second identity in \eqref{coord} gives $\partial_r u_i=u_i/(2(r-d_i))$, with an analogous formula for $s$. Subtracting the two partial-fraction equations at $r,s$ gives orthogonality of these tangent vectors; differentiating with respect to the rational variable gives their squared lengths $(s-r)/(4P(r))$ and $-(s-r)/(4P(s))$. Furthermore $D_h\partial_r u=r\partial_r u-u/2$, so the compression of $D_h$ to the tangent plane has these orthogonal eigenvectors with eigenvalues $r,s$. The metric pulled back from the scaled ellipsoid is therefore
\[
 (s-r)\left(\frac{1-\mu r}{4P(r)}\dd r^2
              -\frac{1-\mu s}{4P(s)}\dd s^2\right).
\]
Write $W=P/(1-\mu t)$ and $T_t=4W\partial_t^2+2W'\partial_t$. Substituting the metric and its determinant into the formula for the positive Laplacian yields $(-T_r+T_s)/(s-r)$. A product of factors solves its eigenvalue equation if both factors satisfy
\begin{equation}\label{ode}
 (-T_t+\lambda t)E(t)=H E(t)
\end{equation}
with common separation constant $H$.

For three prescribed coordinate parities $\kappa_i\in\{0,1\}$ choose the Frobenius exponent $\kappa_i/2$ at $d_i$. This gives regular boundary problems. In the first interval put $r=h\sin^2 v$, and in the second put $s=1-(1-h)\sin^2 v$, where $0\le v\le\pi/2$. The operators become
\[
 T_r=\rho_r\partial_v\rho_r\partial_v,\qquad
 T_s=-\rho_s\partial_v\rho_s\partial_v,\qquad
 \rho_r^2=\frac{1-r}{1-\mu r},\quad
 \rho_s^2=\frac{s}{1-\mu s}.
\]
This follows by the chain rule, using $r'(v)^2=4r(h-r)$ and $s'(v)^2=4(1-s)(s-h)$. The weights $\rho$ are positive and analytic for fixed $0<h<1$, $\mu$ small. In $L^2(\dd v/\rho)$ the first and second equations are regular Sturm problems with the first operator bounded below and the second bounded above. At each endpoint use Neumann when the corresponding $\kappa_i=0$, Dirichlet when it is one. All coefficients at the endpoints have even extensions in the endpoint distance $v$ or $\pi/2-v$. Ordinary differential equation uniqueness, applied to the even and odd extensions, shows that the endpoint solution is a nonzero analytic factor in $t-d_i$ times $|t-d_i|^{\kappa_i/2}$. Thus the same local branch in \eqref{ode} is unique up to a constant for the chosen exponent.

For the two problems label the internal zero counts by $n,m\ge0$ and the respective eigenvalues by increasing $H$ in the first interval and decreasing $H$ in the second. Each scalar eigenvalue is simple. Its derivative in $\lambda$ equals the square-norm weighted mean of $r$ or $s$, by differentiating the normalized eigenfunction equation. These derivatives lie, respectively, in $(0,h)$ and $(h,1)$, because the eigenfunctions have positive square norm on the interiors. Hence any intersection of the two eigenvalue curves is unique and transverse. The two simple regular eigenvalue curves $H_1(\lambda;\mu)$ and $H_2(\lambda;\mu)$ depend locally analytically on the parameters: their shooting functions have simple roots. The derivative of $H_1-H_2$ in $\lambda$ is nonzero, so the implicit function theorem gives analytic continuation of their intersection.

At an intersection the two factors, divided by $\prod_i|t-d_i|^{\kappa_i/2}$, are restrictions of one analytic function $G$ through $d_2=h$, after multiplication by constants. Indeed the Frobenius series for the prescribed exponent is unique, and its leading coefficient is nonzero. The product in an octant extends with coordinate parities to a constant times
\begin{equation}\label{realprod}
 u_1^{\kappa_1}u_2^{\kappa_2}u_3^{\kappa_3}G(r)G(s).
\end{equation}
This follows from \eqref{coord} and the fact that the factors $|r-d_i|^{\kappa_i/2}|s-d_i|^{\kappa_i/2}$ equal $|P'(d_i)|^{\kappa_i/2}|u_i|^{\kappa_i}$. Away from $r=s=h$, the roots are simple and depend analytically on $u$, so the local analytic factors in \eqref{realprod} give smoothness. At the corner write $M=(r+s)/2$ and $\delta=(s-r)/2$. The analytic product $G(M-\delta)G(M+\delta)$ is even in $\delta$. Its convergent Taylor series near $(h,0)$ is therefore a convergent power series in $(M-h,\delta^2)$. In fact, by \eqref{coord},
\[
 r+s=\sum_i u_i^2\sum_{j\ne i}d_j,\qquad
 rs=\sum_i u_i^2\prod_{j\ne i}d_j .
\]
Thus $M$ and $\delta^2=(r+s)^2/4-rs$ are polynomial in $u$. Substituting them into that power series proves analyticity of \eqref{realprod} across the corner. The eigenfunction equation, valid on the dense union of open octants, holds globally by continuity.

\subsection{All spherical labels}
\begin{proposition}\label{sphericallabels}
For $0<h<1$ and $\mu=0$, the degree-$\ell$ separated modes with zero counts $n,m$ and parities $\kappa_i$ satisfying $2n+2m+\sum_i\kappa_i=\ell$ form a basis of the spherical eigenspace. They have distinct separation values, ordered by $k=2p-\kappa_2$ for $p=2n+\kappa_1+\kappa_2$. Their separation values are precisely the eigenvalues of $H_h$.
\end{proposition}
\begin{proof}
At $\mu=0$ fix the eigenvalue $\Lambda=\ell(\ell+1)$. For a label satisfying
\begin{equation}\label{labels}
 2n+2m+\kappa_1+\kappa_2+\kappa_3=\ell
\end{equation}
we construct both separated factors. Place $n$ ordered roots in $(0,h)$ and $m$ in $(h,1)$; call their combined list $\theta_j$. Minimize
\[
 -2\sum_{j<k}\log|\theta_j-\theta_k|
 -\sum_{j,i}(\kappa_i+1/2)\log|\theta_j-d_i|.
\]
It tends to $+\infty$ at the boundary of the ordered region; thus it has an interior minimum. For any vector $v$ of root variations, the Hessian quadratic form is
\[
 2\sum_{j<k}\frac{(v_j-v_k)^2}{(\theta_j-\theta_k)^2}
 +\sum_{j,i}(\kappa_i+1/2)\frac{v_j^2}{(\theta_j-d_i)^2},
\]
which is positive unless $v=0$. The ordered region is convex; thus the minimum is unique. For an empty root list we use an empty product. At an interior minimum,
\[
 2\sum_{k\ne j}(\theta_j-\theta_k)^{-1}
       +\sum_i(\kappa_i+1/2)(\theta_j-d_i)^{-1}=0.
\]
Set $E(t)=\prod_i|t-d_i|^{\kappa_i/2}\prod_j(t-\theta_j)$. The quotient $T_tE/E$ with $W=P$ is rational by its logarithmic derivatives. At an ordinary root its possible simple pole, divided by $4P(\theta_j)$, is the last displayed expression, so vanishes. At an endpoint the exponent $0$ or $1/2$ eliminates the possible pole: writing $E\sim(t-d_i)^\gamma$, the singular coefficient is $P'(d_i)(4\gamma(\gamma-1)+2\gamma)$, which is zero.

At infinity $E'/E=\ell/(2t)+O(t^{-2})$ and $E''/E=(\ell/2)(\ell/2-1)t^{-2}+O(t^{-3})$. As $P(t)=t^3+O(t^2)$, the coefficient of $t$ in $T_tE/E$ is $4(\ell/2)(\ell/2-1)+6(\ell/2)=\Lambda$. Since there are no poles, $T_tE/E=\Lambda t-H$ for a constant $H$. Equation \eqref{ode} and the extension \eqref{realprod} yield an eigenfunction on the sphere.

Different labels have different $H$. Indeed their parity triples have the same sum modulo two by \eqref{labels}, so they share at least one endpoint parity (three opposite bits would reverse the parity sum). If their $H$ were equal, equation uniqueness for the common Frobenius exponent at that endpoint would make the factors proportional there. Their logarithmic derivatives, which are rational, would be identical; the residues give the common parities and roots, hence the same label.

Put
\[
 p=2n+\kappa_1+\kappa_2,\qquad q=2m+\kappa_2+\kappa_3=\ell-p+\kappa_2.
\]
For $p=0$ only $\kappa_2=0$ is possible. For each $1\le p\le\ell$, either value of $\kappa_2$ is allowed: division of $p-\kappa_2$ and $\ell-p$ by two gives the unique pairs $(n,\kappa_1)$ and $(m,\kappa_3)$ as quotients and remainders. Thus there are exactly $2\ell+1$ distinct labels.

\medskip\noindent\textit{Ordering and the angular momentum operator.}
For $\mu=0$, as $h\downarrow0$ the first regular equation has $\rho_r\to1$ and $r\to0$ uniformly. Its eigenvalue $H$ tends to $p^2$: the limiting regular operator is $-\partial_v^2$ on $[0,\pi/2]$ with the indicated endpoint conditions, and the square root of its $n$th zero-count eigenvalue is $2n+\kappa_1+\kappa_2$. The forms in $L^2(\dd v/\rho_r)$ have gradient term $\int\rho_r|E'|^2\dd v$ and potential term $\int \Lambda r|E|^2\dd v/\rho_r$. Their coefficients and the norm weights converge uniformly, so the min--max principle gives the stated limit. As $h\uparrow1$, apply the same comparison to the negative of the second regular operator. Here $\rho_s\to1$ and $s\to1$, giving $H\to\Lambda-q^2$. The first limit orders different $p$, and the second orders the two labels of a fixed $p>0$ with $\kappa_2=1$ first, since then $q$ is larger. The labels are simple for all interior $h$ and continuous (from the unique intersections, or the minimum construction), so the ordering does not change. In increasing $H$ order the zero-based index is
\begin{equation}\label{Horder}
 k=2p-\kappa_2.
\end{equation}

For any real symmetric $3\times3$ matrix $D$, write $H_D=\sum_{i,j}D_{ij}J_iJ_j$, with $H_I=\Lambda I$ on the degree-$\ell$ space. In the spherical octant the expression for $D_h$ is
\begin{equation}\label{Ham}
 H_{D_h}=\frac{-sT_r+rT_s}{s-r}\qquad(\mu=0).
\end{equation}
To verify this, rotation by a right angle in the tangent plane, $u\times\cdot$, interchanges the two orthogonal eigendirections of the compressed $D_h$. The two second-order expressions therefore have the same principal symbol. Both are formally self-adjoint for spherical area: for the right side the density is $(s-r)/(4\sqrt{-P(r)P(s)})$, so integration by parts in each variable applies to its associated $T$. The difference is thus a real formally self-adjoint differential operator of order at most one. A real formally self-adjoint first-order operator has zero principal symbol, and both expressions annihilate constants, so its zeroth-order coefficient vanishes too. This proves \eqref{Ham}. Using \eqref{ode} at $\mu=0$ gives $H_{D_h}E(r)E(s)=H E(r)E(s)$. All $2\ell+1$ distinct values correspond to the full degree-$\ell$ space by its dimension. This proves the simplicity and ordering of $H_h$ used in Theorem~\ref{gaps}.
\end{proof}

\section{Spectral gaps of equivariant families}
We first establish a matrix result that prevents very small gaps from being obscured by perturbation errors.
\begin{theorem}\label{matrix}
Let $V_\ell$ be the real spherical-harmonic space of degree $\ell\ge1$. Let $M(t,D)$ be a real symmetric endomorphism of $V_\ell$ that is jointly analytic near $t=0$ and the rotation orbits of $D_h$ for $0\le h\le1$. Assume rotation equivariance
$M(t,RDR^T)=\mathcal U_RM(t,D)\mathcal U_R^{-1}$, where $\mathcal U_R$ is the spherical rotation representation, and
\[
 M(0,D)=s(D)I+\gamma H_D,\qquad \gamma\ne0.
\]
In increasing order for $\operatorname{sign}(\gamma)M(t,D_h)$, let $G_k(t,h)$ be the successive gaps. Then for small $|t|$, simultaneously for all $0<h<1$,
\[
 G_k(t,h)=|\gamma|g_k(h)(1+O(|t|)).
\]
The constants may depend on the family and $\ell$. The endpoint collapsing gaps have the analytic factors $h^p$ and $(1-h)^p$ specified in Theorem~\ref{gaps}; after division by these factors they have strictly positive one-sided analytic extensions.
\end{theorem}
\begin{proof}
We first compute the collapsing gaps of $H_h$. Choose the complex normalized angular momentum basis $|m\rangle$, $-\ell\le m\le\ell$, with
\[
 J_3|m\rangle=m|m\rangle,\quad
 J_\pm|m\rangle=\sqrt{\Lambda-m(m\pm1)}\,|m\pm1\rangle.
\]
These follow from the angular momentum commutation relations, $\sum_iJ_i^2=\Lambda I$, and the phase choice giving positive ladder coefficients. Thus
\[
 H_h=J_3^2+hV,\qquad
 V=J_2^2=\tfrac12(\Lambda I-J_3^2)-\tfrac14(J_+^2+J_-^2).
\]
For $1\le p\le\ell$, let $P_p$ project onto $|p\rangle,|-p\rangle$ and $Q_p=I-P_p$. At spectral parameter $z$ close to $p^2$, the $Q_p$ block is invertible for small $h$. Solving for the complementary component of an eigenvector gives the effective two-by-two matrix
\begin{equation}\label{Schur}
 P_p(H_h-zI)P_p+h^2 P_pVQ_p(zI-Q_pH_hQ_p)^{-1}Q_pVP_p.
\end{equation}
The inverse is taken on $Q_pV_\ell$ (complexified). The kernel equation for \eqref{Schur}, with the eliminated component restored, is equivalent to the original eigenvalue equation. In the basis $\{|p\rangle,|-p\rangle\}$ the entries of \eqref{Schur} are real for real $z,h$ and invariant under exchanging the two modes, by reflection symmetry of the ladder coefficients. Thus the matrix is $\left(\begin{smallmatrix}A&B\\B&A\end{smallmatrix}\right)$ with $A(z,h)=p^2-z+O(h)$.

The inverse in \eqref{Schur} has a convergent Neumann expansion around the diagonal $Q_pJ_3^2Q_p$, uniformly for $z$ in a small disc about $p^2$. In every coefficient of $h^r$ connecting $p$ to $-p$, each of the $r$ factors $V$ changes the magnetic index by at most two. Hence $r\ge p$, and at $r=p$ precisely the path $p,p-2,\ldots,-p$ is possible. For $p=1$ this is the direct off-diagonal entry of $P_pVP_p$. The $2p$ consecutive lowering coefficients along the chain have product
\[
 \prod_{k=-p+1}^{p}\sqrt{\Lambda-k(k-1)}
 =\prod_{k=-p+1}^{p}\sqrt{(\ell+k)(\ell-k+1)}
 =\frac{(\ell+p)!}{(\ell-p)!}.
\]
Each factor sequence under the square root runs through the same integers $\ell-p+1,\ldots,\ell+p$. It follows that
\[
 B(z,h)=\frac{(-h/4)^p(\ell+p)!/(\ell-p)!}
               {\prod_{j=1}^{p-1}(z-(p-2j)^2)}+O_\ell(h^{p+1}).
\]
The two roots $z_\pm$ solve $A(z_\pm,h)\pm B(z_\pm,h)=0$. They are $p^2+O(h)$ by the matrix norm estimate, and $\partial_z A=-1+O(h)$ uniformly nearby. The coefficient of $h^p$ in $B$ is analytic in $z$ and nonzero at $p^2$, so $B(z_\pm,h)=B(p^2,h)+O_\ell(h^{p+1})$. Subtracting the two equations and applying the mean value theorem to $A$ gives $|z_+-z_-|=2|B(p^2,h)|(1+O_\ell(h))$. Since the denominator at $p^2$ is $4^{p-1}((p-1)!)^2$, this gives
\[
 g_{2p}(h)=C_{\ell p}h^p(1+O_\ell(h)).
\]
The two indices are $2p-1$ and $2p$ by \eqref{Horder}. Interchanging the first and third axes and changing the sign of one coordinate is implemented by a rotation; it sends $D_h$ to $I-D_{1-h}$. Thus $H_h$ is unitarily equivalent to $\Lambda I-H_{1-h}$, giving the reflected gap formula. Noncollapsing gaps have positive limits; positivity on the compact middle of the parameter interval follows from Proposition~\ref{sphericallabels}. These facts give all two-sided comparisons in Theorem~\ref{gaps}.

We now prove the uniform statement for $M$. Multiplying by the sign of $\gamma$ reduces to $\gamma>0$. Near $h=0$, allow all transverse parameters
\[
 D=\begin{pmatrix}d+x&y&0\\ y&d-x&0\\0&0&1\end{pmatrix}.
\]
Take the isolated two-dimensional group of eigenvalues of $M$ which at the origin corresponds to $m=\pm p$. The Riesz projector is real analytic, defined by a fixed contour around this pair. If $P(t,D)$ is that projection and $P_0$ the original two-dimensional projection, then
\[
 U=P(t,D)|_{P_0V_\ell}
       \bigl(P_0P(t,D)P_0|_{P_0V_\ell}\bigr)^{-1/2}
\]
is an isometric moving frame. The square root is analytic near the identity by the convergent binomial expansion, and is equivariant under rotations preserving the original space. Thus the restricted matrix in this fixed real orthonormal frame is a real analytic symmetric matrix. Remove its trace and write it as
$\left(\begin{smallmatrix}A&B\\B&-A\end{smallmatrix}\right)$.
Under rotation about the third axis by angle $\theta$, $w=x+\ii y$ is multiplied by $e^{2\ii\theta}$ and the original two-dimensional real representation rotates by angle $p\theta$ (choose its orientation accordingly). Writing $R_\alpha$ for a planar rotation through $\alpha$, the conjugation $R_{p\theta}\left(\begin{smallmatrix}A&B\\B&-A\end{smallmatrix}\right)R_{-p\theta}$ sends $A+\ii B$ to $e^{2\ii p\theta}(A+\ii B)$. Expand its real analytic expression in $w,\bar w,t,d$. Each monomial $w^a\bar w^b$ with a nonzero coefficient must have $a-b=p$, by uniqueness of the power series and the rotation character. Consequently
\[
 A+\ii B=w^p f(t,d,|w|^2)
\]
with $f$ analytic in its real arguments; the other orientation would conjugate this formula. On $d=h/2$, $w=-h/2$ the exact gap is $2(h/2)^p|f(t,h/2,h^2/4)|$. The computed leading constant and the assumption at $t=0$ give
$2^{1-p}|f(0,0,0)|=\gamma C_{\ell p}>0$.
The modulus is therefore analytic and uniformly bounded away from zero in a small parameter rectangle. Its relative change between $t$ and zero is $O(|t|)$ there, by bounded first $t$ derivative and the positive lower bound for the denominator. Multiplication by $h^p$ gives precisely the desired relative estimate, even if $h$ is arbitrarily small compared with $t$.

At $h=1$, applying the rotation-equivariant transverse parametrization around the repeated second and third axes yields the corresponding factor $(1-h)^p$. Its leading coefficient at $t=0$ is positive by the reflected gap formula for $H_h$. Noncollapsing gaps at either endpoint extend one-sided analytically using the same two-dimensional compressions and the isolated simple branches, and have positive lower bounds. Finally on any closed interior subinterval all eigenvalues are uniformly separated for $t=0$; ordinary analytic perturbation, compactness and positive lower bounds of the gaps give the same relative estimate. A finite covering by the two endpoint neighborhoods and an interior interval completes the proof.
\end{proof}

\begin{corollary}\label{line}
For fixed small $t,d$ and a small circle $|w|=r>0$ in the transverse parameter plane about either axisymmetric limit, the two real eigenlines in the isolated $p$-block are orientable around the circle if and only if $p$ is even.
\end{corollary}
\begin{proof}
In the analytic single-valued frame in the proof, the eigenvector angle of the traceless real symmetric matrix equals half the argument of $A+\ii B$ up to a fixed multiple of $\pi/2$. For a circle in $w$, the factor $f(t,d,r^2)$ is constant and nonzero. Thus the line angle winds by $p\pi$. The continuously chosen unit eigenvector returns with sign $(-1)^p$, which is exactly the orientability criterion for a real line over a circle.
\end{proof}

\section{Transfer to the true ellipsoidal cluster}
We verify the analytic assumptions of the matrix theorem for the pulled-back Laplacian.

\noindent\textit{Construction of the cluster matrix.} For a symmetric $D$ in a neighborhood of the compact family in Theorem~\ref{matrix}, and $|\mu|$ small, pull back the induced metric of $(I-\mu D)^{1/2}S^2$ to $S^2$ and conjugate the Laplace--Beltrami operator by the square root of its area-density ratio to the fixed Hilbert space $L^2(S^2)$. The coefficients of the resulting real operator are jointly analytic in the parameters as differential operators $H^2(S^2)\to L^2(S^2)$. Fix a contour isolating $\Lambda$ from the other spherical eigenvalues. On it the unperturbed resolvent is uniformly bounded $L^2\to H^2$, and the operator perturbation has small $H^2\to L^2$ norm uniformly on the compact $D$ family. A convergent Neumann series gives the jointly analytic resolvent there.

The Riesz projection has constant rank $2\ell+1$ and is norm-close to the original spherical projection. The moving-frame construction of Theorem~\ref{matrix}, now on the whole cluster, gives a real symmetric matrix $L(\mu,D)$ representing the exact scaled spectrum. All constructions commute with rotations. Hence
\[
 M(\mu,D)=\frac{L(\mu,D)-\Lambda I}{\mu}
\]
extends analytically across $\mu=0$ and is equivariant.

\noindent\textit{First variation.}
The embedding has variation vector $-Du/2$ at $\mu=0$. Its tangential component is generated by a reparametrization. In the area-density conjugated operator, differentiating the corresponding unitary pullback gives a commutator $[X,-\Delta_{S^2}]$ with the generator $X$ (the choice of pullback orientation changes the sign). For spherical harmonics $f,g$ of degree $\ell$, self-adjointness gives
\[
 \langle [X,-\Delta_{S^2}]f,g\rangle=
 \Lambda\langle Xf,g\rangle-\Lambda\langle Xf,g\rangle=0 .
\]
The normal component is $\varphi u$ with $\varphi=-u^TDu/2$. Differentiating the radial embedding $(1+\mu\varphi)u$ on tangent vectors gives metric variation $2\varphi g=-(u^TDu)g$, since the derivative of $u$ in a tangent direction is that direction and the derivative of $\varphi$ multiplies the normal. The first variation of the Dirichlet energy is zero by two-dimensional conformal invariance, and the area-density derivative is $-u^TDu$.

In the cluster frame at $\mu=0$ all represented vectors lie in the eigenspace of $\Lambda$. The derivative of the moving frame contributes zero to the compressed derivative by differentiation of the isometry identity. Equivalently for the generalized eigenvalue forms $a_\mu$ and $b_\mu$, differentiation at the common eigenvalue gives $a'_0(f,g)-\Lambda b'_0(f,g)$; the derivatives of vectors cancel because $a_0=\Lambda b_0$ when one argument is in the eigenspace. Substitution of the normal variation yields
\begin{equation}\label{first}
 M(0,D)=\Lambda\Pi_\ell(u^TDu)\Pi_\ell
 =\frac{\Lambda}{(2\ell-1)(2\ell+3)}
   \bigl((2\Lambda-1)(\tr D)I-2H_D\bigr),
\end{equation}
where $\Pi_\ell$ is the spherical spectral projection.

To verify the second identity it suffices by rotation and linearity to take the rank-one matrix $D=e_3e_3^T$. The normalized spherical-harmonic recurrence for multiplication by $u_3=\cos\phi$ has two coefficients, onto degrees $\ell+1$ and $\ell-1$ at fixed magnetic index $m$, whose squares are respectively
\[
 \frac{(\ell+1)^2-m^2}{(2\ell+1)(2\ell+3)},\qquad
 \frac{\ell^2-m^2}{(2\ell-1)(2\ell+1)}.
\]
These are the usual associated Legendre three-term recurrence with the $L^2$ normalization; multiplying twice and projecting onto degree $\ell$ gives their sum. Combining the fractions gives $(2\Lambda-1-2m^2)/((2\ell-1)(2\ell+3))$, which proves \eqref{first}. For $\ell\ge1$ its angular momentum coefficient is negative. Apply Theorem~\ref{matrix} with $\gamma=-K_\ell$, reverse the sorted indices, and multiply back by $\mu$. This gives \eqref{truegap} with a positive gap for every interior $h$. The two-sided gap comparisons show the smallest-gap order stated in Theorem~\ref{gaps}, and the same formula gives sharp limiting ratios at each coalescence, such as
\[
 \lim_{\substack{\mu\downarrow0,\ h\downarrow0}}
 \frac{a^2(\lambda_1-\lambda_0)}{\mu h^\ell}=K_\ell C_{\ell\ell}.
\]
Taking a minimum over finitely many fixed-degree neighborhoods proves the finite-cutoff assertion.

\noindent\textit{Continuation of separation labels.} Fix interior $h$ and the spherical eigenspace window around $\Lambda$; by the same uniform perturbation argument, it contains exactly $2\ell+1$ eigenvalues for $0\le\mu\le\mu_\ell$ with no eigenvalues near its endpoints. Continue each transverse intersection in \eqref{ode} at $\mu=0$ using its nonzero derivative difference in $\lambda$. The eigenfunction constructed by \eqref{realprod} is a true scaled eigenfunction at every continued intersection. It cannot leave the fixed window, since it varies continuously and the endpoint bands have no eigenvalues.

If a continuation had a finite terminal $\mu\le\mu_\ell$, choose a subsequence of its $\lambda$ values converging in the compact window. For fixed $h$ the regular coefficients remain nonsingular, and their individual $H$ eigenvalues with fixed labels are continuous in $(\mu,\lambda)$ by comparison of their forms or shooting equations. The limit is therefore another transverse intersection; it continues the branch past a purported interior terminal value. This reaches the whole parameter interval. Differentiating at the spherical end, \eqref{first} shows that the initial separation label with index $k$ has the ordered energy index $2\ell-k$. The simplicity in Theorem~\ref{gaps} throughout $0<\mu\le\mu_\ell$ keeps the branches distinct and preserves their order. All cluster eigenfunctions are therefore identified by the separation labels.

\section{Counting the nodal domains}
\subsection{Triaxial ellipsoids}
For a separated branch, write $x,y,z$ for its three parities and $n,m$ for the numbers of simple interior zeros of its two factors. In each rectangle of \eqref{coord}, the zero curves split it into $(n+1)(m+1)$ open cells. Number the intervals in increasing $r,s$ by $i=0,\ldots,n$ and $j=0,\ldots,m$. Each cell has eight open copies, according to the coordinate signs. The copies can meet through a nonzero coordinate face exactly as follows:
\[
\begin{array}{c|c|c}
\text{sign changed}&\text{face}&\text{condition}\\ \hline
u_1&r=0&i=0,\ x=0\\
u_2&r=h\text{ or }s=h&(i=n\text{ or }j=0),\ y=0\\
u_3&s=1&j=m,\ z=0.
\end{array}
\]
Indeed, in \eqref{coord} a coordinate vanishes exactly at the indicated face(s). An odd parity gives a zero by \eqref{realprod}; an even parity allows a crossing through the face interior because neither remaining factor vanishes there. Conversely any path changing the coordinate sign must pass through such a face where the function is nonzero. No nonzero path can change the cell index, since $r,s$ are continuous globally and it would cross a zero level.

The same coordinate-vanishing conditions hold at corners. A sufficiently small coordinate ball about any nonzero boundary point lies in the nonzero set and meets an open octant since the open octants are dense. The ball connects the boundary point to a cell interior. Hence the components of the nonzero set are exactly the orbits of those coordinate-sign flips on the eight copies of each cell. If there are $e$ allowed flips, the cell contributes $2^{3-e}$ domains. Even if the middle coordinate is accessible through two distinct faces, it is only one independent flip.

Put $p=2n+x+y$ and $q_0=\ell-p=2m+z$. The first and third sign contributions are
\[
 X_i=2-\mathbf1_{\{i=0,x=0\}},\qquad
 Z_j=2-\mathbf1_{\{j=m,z=0\}},
\]
so their sums are $p+1-y$ and $q_0+1$. If $y=1$, the middle sign contribution is two for every cell; if $y=0$, it is one plus the indicator of $i<n$ and $j>0$. In the latter case $\sum_{i<n}X_i=(p-1)_+$: for $n=0$ the sum is empty and $p=x\in\{0,1\}$; for $n\ge1$ the omitted term $X_n=2$ reduces the total $p+1$ to $p-1$. Likewise, $\sum_{j>0}Z_j=(q_0-1)_+$, because $q_0=z\in\{0,1\}$ for $m=0$ and $Z_0=2$ for $m\ge1$. Here $v_+=\max(v,0)$. The number of domains is consequently
\begin{equation}\label{counts}
 \mathcal N=
 \begin{cases}
 2p(\ell+1-p),&y=1,\\
 (p+1)(q_0+1)+(p-1)_+(q_0-1)_+,&y=0.
 \end{cases}
\end{equation}
For separation index $k=2p-y$, formula \eqref{counts} yields $\mathcal N=\widehat N_k$: the even interior formula follows by expanding the two products, and the endpoints give $\ell+1$. The sequence is palindromic, since reversal interchanges $p$ with $\ell+1-p$ on odd indices and with $\ell-p$ on even indices. Thus increasing energy index $2\ell-k$ has count $\widehat N_{2\ell-k}=\widehat N_k$. The simplicity established above ensures all real eigenfunctions in these clusters are represented by separated branches up to a scalar.

\subsection{Axisymmetric ellipsoids}
Let $A$ be the repeated axis and $B$ the polar axis. If $e=1-B^2/A^2$, the metric after dividing by $A^2$ in polar and azimuthal angles $\phi,\theta$ is
\[
 (1-e\sin^2\phi)\dd\phi^2+\sin^2\phi\dd\theta^2.
\]
The pulled-back projection of the degree-$\ell$ cluster commutes with axial rotations. Projecting the original spherical space and using the inverse square root of the Gram matrix gives an equivariant isometry onto the cluster as before. Its real rotation representation contains one one-dimensional frequency-zero block and one two-dimensional real block at each frequency $m=1,\ldots,\ell$. The real symmetric restricted operator is scalar on each block, because a symmetric matrix commuting with all plane rotations is scalar. Formula \eqref{first} for $D=\operatorname{diag}(0,0,1)$ yields
\[
 A^2\lambda_m=\Lambda+
 e\frac{\Lambda(2\Lambda-1-2m^2)}{(2\ell-1)(2\ell+3)}
 +O_\ell(e^2).
\]
For $e>0$ the distinct blocks are ordered by decreasing $m$ (oblate); for $e<0$ they are ordered by increasing $m$ (prolate) for sufficiently small $|e|$.

A complex mode with frequency $m$ has radial factor satisfying
\[
 -\left(\frac{\sin\phi}{\sqrt{1-e\sin^2\phi}}v'\right)'
 +\frac{m^2\sqrt{1-e\sin^2\phi}}{\sin\phi}v
 = A^2\lambda_m\sin\phi\sqrt{1-e\sin^2\phi}\,v.
\]
At either pole the regular solution is unique up to scalar. In the angular distance $r$ from the pole the regular solution equals $r^m$ times an even analytic function with nonzero leading coefficient, corresponding to the indicial root $+m$. For $m>0$ the singular solution with leading $r^{-m}$ is excluded by finite energy. For $m=0$, the logarithmic branch has derivative of order $r^{-1}$ and infinite Dirichlet energy $\int_0^\varepsilon r^{-2}\sin r\dd r$. Thus the smooth eigenfunction lies on the regular branch at both poles. The coefficient of each successive positive even term in the recurrence for the regular solution is $2j(2j+2m)$, $j\ge1$, and is never zero. The normalized leading coefficient can be taken one at either pole separately, so the regular factor and its derivatives vary continuously in the small parameters on a common pole neighborhood and introduce no new internal zeros there.

On the sphere the factor is $P_\ell^m(\cos\phi)$, with $\ell-m$ simple interior zeros: $P_\ell$ has $\ell$ simple roots by polynomial orthogonality, and repeated Rolle's theorem gives the corresponding number of simple derivative roots; multiplication by $(1-\cos^2\phi)^{m/2}$ is nonzero on the interior. On a compact subinterval away from the two poles the normalized shooting solution and derivative are continuous in $e$, so each simple zero persists uniquely in a small disjoint neighborhood by the derivative sign, and the complement remains nonzero by a positive minimum. Thus the zero count is stable.

Any nonzero real mode with $m>0$ has the form $v(\phi)(C\cos m\theta+D\sin m\theta)$, with $(C,D)\ne(0,0)$. It has $2m$ sectors and each of them splits into $\ell+1-m$ radial pieces. Both poles vanish, so there is no additional connectivity there. For $m=0$ there are $\ell+1$ belts or caps with no angular subdivision. This gives exactly $N_0$ and $N_{2m-1}=N_{2m}$ in the increasing-frequency ordering; the energy ordering just proved establishes the two axisymmetric sequences. For example, at $\ell=2$ the oblate sequence is $(4,4,4,4,3)$ and the prolate sequence is $(3,4,4,4,4)$. This proves Theorem~\ref{main}; the degree-zero count follows from constancy.

\section{Extensions and computational remarks}
\begin{corollary}
Let $\ell\ge1$ and consider the spherical Schr\"odinger operator
\[
 -\Delta_{S^2}+t u^TDu+t^2U(t,D,u).
\]
Assume $U$ is a real bounded multiplication operator jointly analytic in the parameters near $t=0$ and the rotation orbits of $D_h$, with $U(t,RDR^T,Ru)=U(t,D,u)$. For $D=D_h$ and small $t>0$ the consecutive gaps in the degree-$\ell$ cluster equal
\[
 \frac{tK_\ell}{\Lambda}g_{2\ell-j}(h)(1+O_\ell(t)),\qquad 0\le j<2\ell,
\]
uniformly on $0<h<1$ (the constant may also depend on $U$). The orientability criterion of Corollary~\ref{line} applies to the same transverse parameter circles.
\end{corollary}
\begin{proof}
The isolated-cluster matrix is analytic and equivariant by the same resolvent and moving-frame construction. After subtracting $\Lambda I$ and dividing by $t$, the value of the divided matrix at $t=0$ is $\Pi_\ell(u^TDu)\Pi_\ell$, namely \eqref{first} divided by $\Lambda$. The negative angular momentum coefficient is $-K_\ell/\Lambda$, so Theorem~\ref{matrix} and Corollary~\ref{line} give both claims.
\end{proof}

\begin{remark}[Rational gap enclosures]
The first-order gap coefficients $g_k(h)$ at rational $h$ admit exact rational interval bounds via Sturm bisection. In the rescaled basis $\binom{2\ell}{\ell+m}^{-1/2}|m\rangle$, the raising and lowering coefficients become $\ell-m$ and $\ell+m$, respectively, by the ratios of consecutive binomial coefficients. If $h=c/d$ is rational with positive integers $c,d$, the integer matrix $4dH_h$ has diagonal entries $4dm^2+2c(\Lambda-m^2)$ and raising/lowering-by-two entries $-c(\ell\mp m)(\ell\mp m-1)$. Magnetic parity and reversal $m\mapsto-m$ split it into at most four chains. In each chain the matrix is diagonally similar to a symmetric tridiagonal matrix, with positive products $e_i$ of the paired off-diagonal entries. If $b_i$ are its diagonal entries, the scaled leading principal characteristic polynomials at a rational $a_0/b_0$ ($b_0>0$) obey
\[
 P_0=1,\quad P_{-1}=0,\quad
 P_i=(a_0-b_i b_0)P_{i-1}-e_i b_0^2P_{i-2}.
\]
Sign variations after deleting zeros count eigenvalues strictly above the test point, by the elimination pivots away from zeros. The recurrence gives opposite signs to the neighbors of an intermediate zero, and strict interlacing makes the sign immediately to the right of a final zero agree with that of its predecessor. Bisection thus encloses every eigenvalue, detecting any rational root exactly. Since the first-order gaps are positive, refinement terminates at any prescribed relative gap precision. Formula \eqref{truegap} relates these coefficients to the true gaps uniformly.
\end{remark}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}